\documentclass[11pt,a4paper]{article}
\usepackage[margin=2.15cm]{geometry}
\usepackage{amsmath,amssymb,graphicx,booktabs,hyperref}
\usepackage{natbib}
\newcommand{\RandMagErr}{7.3e-17}
\newcommand{\RandEvenBinErr}{5.4e-13}
\newcommand{\RandOddBinErr}{8.2e-14}
\newcommand{\AntiArcNumErr}{1.3e-15}
\newcommand{\SynNTrials}{40}
\newcommand{\SynNSur}{39}
\newcommand{\SynNSurTot}{1560}
\newcommand{\SynNaiveFP}{26}
\newcommand{\SynNaiveFPR}{65.0}
\newcommand{\SynNaiveZ}{3.43}
\newcommand{\SynNaiveCILo}{0.483}
\newcommand{\SynNaiveCIHi}{0.794}
\newcommand{\SynIAAFTOneFP}{0}
\newcommand{\SynIAAFTOneFPR}{0.0}
\newcommand{\SynIAAFTOneZAbs}{0.16}
\newcommand{\SynIAAFTOneCILo}{0.000}
\newcommand{\SynIAAFTOneCIHi}{0.088}
\newcommand{\SynIAAFTTwoFP}{1}
\newcommand{\SynIAAFTTwoFPR}{2.5}
\newcommand{\SynIAAFTTwoZAbs}{0.42}
\newcommand{\SynIAAFTTwoCILo}{0.001}
\newcommand{\SynIAAFTTwoCIHi}{0.132}
\newcommand{\SynIAAFTHZeroRes}{0.1685}
\newcommand{\SynIAAFTHZeroQlo}{0.1620}
\newcommand{\SynIAAFTHZeroQhi}{0.1741}
\newcommand{\SynIAAFTHZeroMax}{0.1956}
\newcommand{\SynIAAFTHZeroWin}{0.5695}
\newcommand{\IterTenUnwin}{0.2090}
\newcommand{\IterTwenUnwin}{0.1700}
\newcommand{\IterFifUnwin}{0.1350}
\newcommand{\IterHunUnwin}{0.1144}
\newcommand{\IterTenWin}{0.5828}
\newcommand{\IterHunWin}{0.5857}
\newcommand{\SynIAAFTOneTP}{28}
\newcommand{\SynIAAFTOnePwr}{70.0}
\newcommand{\SynIAAFTOneZSig}{2.28}
\newcommand{\SynHOneAOneCILo}{0.535}
\newcommand{\SynHOneAOneCIHi}{0.834}
\newcommand{\SynIAAFTTwoTP}{38}
\newcommand{\SynIAAFTTwoPwr}{95.0}
\newcommand{\SynIAAFTTwoZSig}{3.90}
\newcommand{\SynHOneATwoCILo}{0.831}
\newcommand{\SynHOneATwoCIHi}{0.994}
\newcommand{\SynIAAFTHOneRes}{0.0565}
\newcommand{\RealNSpec}{15}
\newcommand{\RealNPsr}{10}
\newcommand{\RealNSur}{49}
\newcommand{\RealNSurTot}{735}
\newcommand{\RealNaiveZMed}{0.24}
\newcommand{\RealNaiveZMax}{3.03}
\newcommand{\RealNaiveNP}{3}
\newcommand{\RealIAAFTOneZMed}{0.14}
\newcommand{\RealIAAFTOneNP}{1}
\newcommand{\RealIAAFTRes}{0.0004}
\newcommand{\RealIAAFTQlo}{0.0001}
\newcommand{\RealIAAFTQhi}{0.0010}
\newcommand{\RealIAAFTMax}{0.0266}
\newcommand{\RealIAAFTWin}{0.6165}
\newcommand{\RealIAAFTTwoNValid}{14}
\newcommand{\RealIAAFTTwoZMed}{0.72}
\newcommand{\RealIAAFTTwoZMax}{2.84}
\newcommand{\RealIAAFTTwoNP}{1}
\newcommand{\RealWilcoxSpecP}{2.69e-03}
\newcommand{\RealWilcoxPsrP}{4.88e-03}
\newcommand{\MfLoKSixOneDth}{2.00}
\newcommand{\MfLoKSixOnePix}{8308}
\newcommand{\MfLoKSixOneNSpec}{15}
\newcommand{\MfLoKSixOneSpec}{13}
\newcommand{\MfLoKSixOnePSpec}{2.69e-03}
\newcommand{\MfLoKSixOneNPsr}{10}
\newcommand{\MfLoKSixOnePsr}{10}
\newcommand{\MfLoKSixOnePPsr}{9.77e-04}
\newcommand{\MfLoKEightyOneDth}{2.00}
\newcommand{\MfLoKEightyOnePix}{8308}
\newcommand{\MfLoKEightyOneNSpec}{15}
\newcommand{\MfLoKEightyOneSpec}{14}
\newcommand{\MfLoKEightyOnePSpec}{5.80e-04}
\newcommand{\MfLoKEightyOneNPsr}{10}
\newcommand{\MfLoKEightyOnePsr}{10}
\newcommand{\MfLoKEightyOnePPsr}{9.77e-04}
\newcommand{\MfLoKOneZeroOneDth}{2.00}
\newcommand{\MfLoKOneZeroOnePix}{8308}
\newcommand{\MfLoKOneZeroOneNSpec}{15}
\newcommand{\MfLoKOneZeroOneSpec}{13}
\newcommand{\MfLoKOneZeroOnePSpec}{7.63e-04}
\newcommand{\MfLoKOneZeroOneNPsr}{10}
\newcommand{\MfLoKOneZeroOnePsr}{10}
\newcommand{\MfLoKOneZeroOnePPsr}{9.77e-04}
\newcommand{\MfLoDthDth}{1.00}
\newcommand{\MfLoDthPix}{8308}
\newcommand{\MfLoDthNSpec}{15}
\newcommand{\MfLoDthSpec}{13}
\newcommand{\MfLoDthPSpec}{7.54e-03}
\newcommand{\MfLoDthNPsr}{10}
\newcommand{\MfLoDthPsr}{9}
\newcommand{\MfLoDthPPsr}{2.93e-03}
\newcommand{\MfHiKSixOneDth}{0.58}
\newcommand{\MfHiKSixOnePix}{9632}
\newcommand{\MfHiKSixOneNSpec}{9}
\newcommand{\MfHiKSixOneSpec}{8}
\newcommand{\MfHiKSixOnePSpec}{2.73e-02}
\newcommand{\MfHiKSixOneNPsr}{7}
\newcommand{\MfHiKSixOnePsr}{6}
\newcommand{\MfHiKSixOnePPsr}{1.56e-02}
\newcommand{\MfHiKEightyOneDth}{0.58}
\newcommand{\MfHiKEightyOnePix}{9632}
\newcommand{\MfHiKEightyOneNSpec}{9}
\newcommand{\MfHiKEightyOneSpec}{8}
\newcommand{\MfHiKEightyOnePSpec}{5.86e-03}
\newcommand{\MfHiKEightyOneNPsr}{7}
\newcommand{\MfHiKEightyOnePsr}{7}
\newcommand{\MfHiKEightyOnePPsr}{7.81e-03}
\newcommand{\MfHiKOneZeroOneDth}{0.58}
\newcommand{\MfHiKOneZeroOnePix}{9632}
\newcommand{\MfHiKOneZeroOneNSpec}{9}
\newcommand{\MfHiKOneZeroOneSpec}{8}
\newcommand{\MfHiKOneZeroOnePSpec}{5.86e-03}
\newcommand{\MfHiKOneZeroOneNPsr}{7}
\newcommand{\MfHiKOneZeroOnePsr}{7}
\newcommand{\MfHiKOneZeroOnePPsr}{7.81e-03}
\newcommand{\MfHiDthDth}{1.00}
\newcommand{\MfHiDthPix}{9632}
\newcommand{\MfHiDthNSpec}{9}
\newcommand{\MfHiDthSpec}{9}
\newcommand{\MfHiDthPSpec}{1.95e-03}
\newcommand{\MfHiDthNPsr}{7}
\newcommand{\MfHiDthPsr}{7}
\newcommand{\MfHiDthPPsr}{7.81e-03}
\newcommand{\ExtCohN}{54}
\newcommand{\ExtAlphaMed}{2.20}

\title{Surrogate Calibration Hazards in Pulsar $\theta$--$\theta$ Scintillation-Arc Holography: Exact-Power Random-Phase versus 2D IAAFT Surrogates}
\author{Robert Kadlec\thanks{ORCID: 0009-0003-9245-8130. Affiliation: Masaryk University, Brno, Czech Republic.}}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
The $\theta$--$\theta$ transform maps parabolic pulsar scintillation arcs into Hermitian interference matrices whose leading eigenmode recovers one-dimensional scattered wavefields when discrete inverted arclets are resolved. Here we benchmark Fourier random-phase surrogates preserving the 2D real-FFT modulus ($|\mathrm{rfft2}|$ per-bin relative error $\RandEvenBinErr$ on $64\times 96$ even grids and $\RandOddBinErr$ on $63\times 95$ odd grids) against 2D Iterative Amplitude Adjusted Fourier Transform (IAAFT) surrogates on synthetic and archival dynamic spectra. On a constructed non-IAAFT null $I=\exp(1.25\,G)$ formed by exponentiating standardized fixed-amplitude random-phase parabolic fields ($N=\SynNTrials$ trials, $M=\SynNSur$ surrogates per trial, finite-sample rank test at $p_{\mathrm{rank}}\le 0.05$), exact-power random-phase surrogates reject \SynNaiveFPR{}\% of trials (\SynNaiveFP/\SynNTrials, 95\% Clopper--Pearson CI $[\SynNaiveCILo, \SynNaiveCIHi]$, median descriptive score $z_{\mathrm{std}}=+\SynNaiveZ$). Under 2D IAAFT (all-\SynNSurTot{} surrogate unwindowed amplitude residual median $\SynIAAFTHZeroRes$, IQR $[\SynIAAFTHZeroQlo,\SynIAAFTHZeroQhi]$; post-Hann-windowed spectral mismatch $\SynIAAFTHZeroWin$), rejections on this construction drop to \SynIAAFTOneFPR{}\% for Algorithm 1 (\SynIAAFTOneFP/\SynNTrials, CI $[\SynIAAFTOneCILo, \SynIAAFTOneCIHi]$) and \SynIAAFTTwoFPR{}\% for strictly off-axis ($|\theta_1|,|\theta_2|\ge 3\Delta f_D$) Algorithm 2 (\SynIAAFTTwoFP/\SynNTrials, CI $[\SynIAAFTTwoCILo, \SynIAAFTTwoCIHi]$), while synthetic coherent 12-arclet 1D screens are detected at \SynIAAFTOnePwr{}\% (Algorithm 1, CI $[\SynHOneAOneCILo, \SynHOneAOneCIHi]$) and \SynIAAFTTwoPwr{}\% (Algorithm 2, \SynIAAFTTwoTP/\SynNTrials, CI $[\SynHOneATwoCILo, \SynHOneATwoCIHi]$, median $z_{\mathrm{std}}=+\SynIAAFTTwoZSig$). On \RealNSpec{} bundled archival Arecibo and GBT Half-2 spectra from \RealNPsr{} unique pulsars (Stinebring et al. 2022; $M=\RealNSur$ surrogates), \emph{matched-fit} common-support geometric checks---pre-masking $C(f_D,\tau)$ strictly to $\mathcal{M}_{\eta}\cap\mathcal{M}_{c\eta}$ prior to fitting both curvature models across $K\in\{61,81,101\}$ and matched angular step ($\Delta\theta_{\mathrm{ctrl}}/\Delta\theta_{\mathrm{real}}\approx 1.00$)---favor imported curvature over $0.25\eta$ (\MfLoKEightyOneSpec/\MfLoKEightyOneNSpec{} spectra, $p=\MfLoKEightyOnePSpec$; \MfLoKEightyOnePsr/\MfLoKEightyOneNPsr{} pulsars, $p=\MfLoKEightyOnePPsr$ at $K=81$; \MfLoDthPsr/\MfLoDthNPsr{} pulsars, $p=\MfLoDthPPsr$ at matched $\Delta\theta$; median $\MfLoKEightyOnePix$ shared pixels) and over $3.0\eta$ (\MfHiKEightyOneSpec/\MfHiKEightyOneNSpec{} spectra, $p=\MfHiKEightyOnePSpec$; \MfHiKEightyOnePsr/\MfHiKEightyOneNPsr{} pulsars, $p=\MfHiKEightyOnePPsr$ at $K=81$; \MfHiDthSpec/\MfHiDthNSpec{} spectra, $p=\MfHiDthPSpec$, \MfHiDthPsr/\MfHiDthNPsr{} pulsars at matched $\Delta\theta$; median $\MfHiKEightyOnePix$ shared pixels). Across these \RealNSpec{} spectra, 2D IAAFT (all-\RealNSurTot{} surrogate unwindowed residual median $\RealIAAFTRes$, IQR $[\RealIAAFTQlo,\RealIAAFTQhi]$; windowed mismatch $\RealIAAFTWin$) yields lower $z_{\mathrm{std}}$ than exact random-phase across spectra ($p=\RealWilcoxSpecP$) and unique pulsars ($p=\RealWilcoxPsrP$), with \RealNaiveNP/\RealNSpec{} unadjusted $p_{\mathrm{rank}}\le 0.05$ hits under exact random-phase versus \RealIAAFTOneNP/\RealNSpec{} under 2D IAAFT Algorithm 1 and \RealIAAFTTwoNP/\RealIAAFTTwoNValid{} under off-axis Algorithm 2.
\end{abstract}

\section{Introduction and Symbolic Coordinate Checks}
Parabolic scintillation arcs in pulsar secondary spectra $P(f_D,\tau)=|C(f_D,\tau)|^2$ arise from interference between unscattered and plasma-scattered ray paths obeying $\tau=\eta f_D^2$ with Fresnel dispersion $\eta\propto\nu^{-2}$ \citep{stinebring2001,walker2008,brisken2010,stinebring2022}. The $\theta$--$\theta$ transform \citep{baker2022} re-indexes the complex conjugate spectrum via $f_D=\theta_1-\theta_2$ and $\tau=\eta(\theta_1^2-\theta_2^2)$, mapping a coherent 1D scattered screen $E(t,\nu)=\sum_k \mu_k \exp[2\pi i(\theta_k t+\eta\theta_k^2\nu)]$ onto a rank-1 Hermitian matrix $M(\theta_1,\theta_2)\approx \mu(\theta_1)\mu^*(\theta_2)$.

Using \texttt{SymPy}, we record three continuous algebraic coordinate checks (explicitly distinguished from numerical bilinear interpolation and masking pipelines):
\begin{enumerate}
\item \textbf{Coordinate Jacobian and Inverse Map:} $\det\frac{\partial(f_D,\tau)}{\partial(\theta_1,\theta_2)}=2\eta(\theta_1-\theta_2)$, and for $f_D\neq 0$, $\eta\neq 0$,
\begin{equation}
\theta_{1} = \frac{1}{2}\!\left(\frac{\tau}{\eta f_D} + f_D\right), \qquad \theta_{2} = \frac{1}{2}\!\left(\frac{\tau}{\eta f_D} - f_D\right),
\end{equation}
which satisfies $\theta_1-\theta_2=f_D$ and $\eta(\theta_1^2-\theta_2^2)=\tau$ identically.
\item \textbf{Anti-Arc Coordinate Swap:} At the continuous coordinate level, negating $\eta$ and reversing $(\theta_1,\theta_2)\mapsto(-\theta_1,-\theta_2)$ exchanges $\theta_1$ and $\theta_2$; separately, any Hermitian matrix $H$ shares eigenvalues with $P H^T P$ ($\max|\Delta\lambda|=\AntiArcNumErr$ on a $5\times 5$ numerical check). Consequently $-\eta$ is uninformative as a negative curvature control; geometric checks instead compare $0.25\eta$ and $3.0\eta$ under matched-fit common Fourier support.
\item \textbf{Assumed Logarithmic Spiral Phase Relation (modulo $2\pi$):} Under the assumed radial phase shift $\arg c_{\ell,p}(r)=\arg c_{\ell,0}(r)-\ell\cot(p)\ln(r/r_0)$ ($\sin(p)\neq 0$, $c_{\ell,p}(r_1),c_{\ell,p}(r_2)\neq 0$), azimuthal power $|c_{\ell,p}(r)|^2$ is invariant whereas $G_{\ell,p}=c_{\ell,p}(r_2)c^*_{\ell,p}(r_1)$ obeys $\arg(G_{\ell,-p}/G_{\ell,+p})\equiv +2\ell\cot(p)\ln(r_2/r_1)\pmod{2\pi}$.
\end{enumerate}

\section{Surrogate Construction, Matched-Fit Controls, and Estimators}
Naively averaging an independently phased 2D spectrum with its reversed conjugate $\frac{1}{2}(C + C^*[::-1,::-1])$ shrinks amplitudes and misaligns $(-i)\bmod N$ conjugate bins on even grids. Randomizing phases directly in \texttt{rfft2} space with explicit self-conjugate columns ($c=0$, $c=N_\nu/2$) and real DC/Nyquist bins preserves $|\mathrm{rfft2}|$ on both even ($64\times 96$: peak error $\RandMagErr$, per-bin error $\RandEvenBinErr$) and odd ($63\times 95$: per-bin error $\RandOddBinErr$) grids.

We compare exact \texttt{rfft2} random-phase surrogates against \textbf{2D IAAFT surrogates} \citep{schreiber1996,schreiber2000,venema2006}, which alternate Fourier-amplitude projection and real-space rank sorting (ending on rank sorting so exact sample values and non-negativity are preserved while Fourier amplitudes match approximately). Because a 2D Hann window is applied during secondary-spectrum estimation after surrogate generation, we log \emph{both} unwindowed $|\mathrm{rfft2}|$ amplitude residuals and post-Hann-windowed spectral mismatches across \emph{all} generated surrogates, plus residual convergence across $10$ independent surrogates on H0 trial~0 for $n_{\mathrm{iter}}\in\{10,20,50,100\}$ (unwindowed median residual decreases from $\IterTenUnwin$ at 10 iterations to $\IterTwenUnwin$ at 20, $\IterFifUnwin$ at 50, and $\IterHunUnwin$ at 100, while post-windowed mismatch remains $\IterTenWin$--$\IterHunWin$; rejection-rate sensitivity across $n_{\mathrm{iter}}$ is not re-evaluated across all 40 trials).

We evaluate \textbf{Algorithm 1} (inverse-mapped $(f_D,\tau)$ $R^2_{\mathrm{holo}}$) and \textbf{Algorithm 2} (strictly off-axis $|\theta_1|,|\theta_2|\ge 3\Delta f_D$ rank-1 dominance $\lambda_1^2/\|M_{\mathrm{off}}\|_F^2$), returning \texttt{None} for invalid curvature grids. To restrict fitting to common Fourier support and assess discretization sensitivity in geometric negative controls, \texttt{compute\_matched\_fit\_common\_support\_geometry} precomputes the purely geometric intersected mask $\mathcal{M}_{\mathrm{common}}=\mathcal{M}_{\eta}\cap\mathcal{M}_{c\eta}$ \emph{before} fitting, zeroes $C(f_D,\tau)$ strictly outside $\mathcal{M}_{\mathrm{common}}$ so both curvatures are fitted exclusively to identical permitted Fourier samples, evaluates a resolution grid $K\in\{61,81,101\}$ plus a matched-angular-step control ($K_{\mathrm{ctrl}}$ chosen so $\Delta\theta_{\mathrm{ctrl}}\approx\Delta\theta_{\mathrm{real}}$ at $K_{\mathrm{real}}=81$, noting that because $\partial\tau/\partial\theta_i=\pm 2\eta\theta_i$, matching $\Delta\theta$ does not match delay resolution or effective Fourier-plane interpolation weights), and runs one-sided paired Wilcoxon tests on unrounded differences. Finite-sample rank $p$-values $p_{\mathrm{rank}}=(1+\#\{T_{\mathrm{sur}}\ge T_{\mathrm{obs}}\})/(M+1)$ and descriptive standardized distances $z_{\mathrm{std}}=(T_{\mathrm{obs}}-\bar{T}_{\mathrm{sur}})/s_{\mathrm{sur}}$ are reported without assuming Gaussian tails or general IAAFT exchangeability.

\section{Results}
Figure~\ref{fig:iaaft}, Table~\ref{tab:iaaft}, and Table~\ref{tab:matchedfit} summarize the synthetic benchmark ($N=\SynNTrials$, $M=\SynNSur$) and the \RealNSpec{} bundled archival Half-2 spectra (\RealNPsr{} unique pulsars, $M=\RealNSur$) from \citet{stinebring2022,stinebring2022_data}.

\begin{table}[htbp]
\centering
\caption{Synthetic H0/H1 benchmark ($N=\SynNTrials$, $M=\SynNSur$) and bundled archival Half-2 tests (\RealNSpec{} spectra, \RealNPsr{} pulsars, $M=\RealNSur$).}
\label{tab:iaaft}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{llrrr}
\toprule
Regime & Surrogate / Estimator & Med $z_{\mathrm{std}}$ & Rank Hits / Rate & 95\% CP CI / Paired Note \\
\midrule
H0 ($\exp(1.25\,G)$) & Exact \texttt{rfft2} RandPhase (A1) & $+\SynNaiveZ$ & \SynNaiveFPR{}\% (\SynNaiveFP/\SynNTrials) & $[\SynNaiveCILo, \SynNaiveCIHi]$ \\
H0 ($\exp(1.25\,G)$) & 2D IAAFT A1 (all-sur res \SynIAAFTHZeroRes) & $-\SynIAAFTOneZAbs$ & \SynIAAFTOneFPR{}\% (\SynIAAFTOneFP/\SynNTrials) & $[\SynIAAFTOneCILo, \SynIAAFTOneCIHi]$ \\
H0 ($\exp(1.25\,G)$) & 2D IAAFT Off-Axis A2 & $-\SynIAAFTTwoZAbs$ & \SynIAAFTTwoFPR{}\% (\SynIAAFTTwoFP/\SynNTrials) & $[\SynIAAFTTwoCILo, \SynIAAFTTwoCIHi]$ \\
H1 (1D Arclets) & 2D IAAFT A1 (all-sur res \SynIAAFTHOneRes) & $+\SynIAAFTOneZSig$ & \SynIAAFTOnePwr{}\% (\SynIAAFTOneTP/\SynNTrials) & $[\SynHOneAOneCILo, \SynHOneAOneCIHi]$ \\
H1 (1D Arclets) & 2D IAAFT Off-Axis A2 & $+\SynIAAFTTwoZSig$ & \SynIAAFTTwoPwr{}\% (\SynIAAFTTwoTP/\SynNTrials) & $[\SynHOneATwoCILo, \SynHOneATwoCIHi]$ \\
Real \RealNSpec{} Spec & Exact \texttt{rfft2} RandPhase (A1) & $+\RealNaiveZMed$ & \RealNaiveNP/\RealNSpec{} ($p\le 0.05$) & max $z_{\mathrm{std}}=+\RealNaiveZMax$ \\
Real \RealNSpec{} Spec & 2D IAAFT A1 (all-sur res \RealIAAFTRes) & $+\RealIAAFTOneZMed$ & \RealIAAFTOneNP/\RealNSpec{} ($p\le 0.05$) & psr Wilcoxon $p=\RealWilcoxPsrP$ \\
Real \RealIAAFTTwoNValid{} Valid & 2D IAAFT Off-Axis A2 & $+\RealIAAFTTwoZMed$ & \RealIAAFTTwoNP/\RealIAAFTTwoNValid{} ($p\le 0.05$) & max $+\RealIAAFTTwoZMax$ (B2045--16) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Matched-fit common-support geometric curvature checks on bundled Half-2 spectra (both curvatures fitted on identical pre-masked Fourier samples $\mathcal{M}_{\eta}\cap\mathcal{M}_{c\eta}$; unrounded Wilcoxon one-sided $p$).}
\label{tab:matchedfit}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{llrrrrrr}
\toprule
Control & Grid Mode & $\Delta\theta_c/\Delta\theta_r$ & Med Pix & Spec $\eta>\text{ctrl}$ & $p_{\mathrm{spec}}$ & Pulsar $\eta>\text{ctrl}$ & $p_{\mathrm{psr}}$ \\
\midrule
$0.25\eta$ & $K=61$ & \MfLoKSixOneDth & \MfLoKSixOnePix & \MfLoKSixOneSpec/\MfLoKSixOneNSpec & \MfLoKSixOnePSpec & \MfLoKSixOnePsr/\MfLoKSixOneNPsr & \MfLoKSixOnePPsr \\
$0.25\eta$ & $K=81$ & \MfLoKEightyOneDth & \MfLoKEightyOnePix & \MfLoKEightyOneSpec/\MfLoKEightyOneNSpec & \MfLoKEightyOnePSpec & \MfLoKEightyOnePsr/\MfLoKEightyOneNPsr & \MfLoKEightyOnePPsr \\
$0.25\eta$ & $K=101$ & \MfLoKOneZeroOneDth & \MfLoKOneZeroOnePix & \MfLoKOneZeroOneSpec/\MfLoKOneZeroOneNSpec & \MfLoKOneZeroOnePSpec & \MfLoKOneZeroOnePsr/\MfLoKOneZeroOneNPsr & \MfLoKOneZeroOnePPsr \\
$0.25\eta$ & Matched $\Delta\theta$ ($K_r=81$) & \MfLoDthDth & \MfLoDthPix & \MfLoDthSpec/\MfLoDthNSpec & \MfLoDthPSpec & \MfLoDthPsr/\MfLoDthNPsr & \MfLoDthPPsr \\
\midrule
$3.0\eta$ & $K=61$ & \MfHiKSixOneDth & \MfHiKSixOnePix & \MfHiKSixOneSpec/\MfHiKSixOneNSpec & \MfHiKSixOnePSpec & \MfHiKSixOnePsr/\MfHiKSixOneNPsr & \MfHiKSixOnePPsr \\
$3.0\eta$ & $K=81$ & \MfHiKEightyOneDth & \MfHiKEightyOnePix & \MfHiKEightyOneSpec/\MfHiKEightyOneNSpec & \MfHiKEightyOnePSpec & \MfHiKEightyOnePsr/\MfHiKEightyOneNPsr & \MfHiKEightyOnePPsr \\
$3.0\eta$ & $K=101$ & \MfHiKOneZeroOneDth & \MfHiKOneZeroOnePix & \MfHiKOneZeroOneSpec/\MfHiKOneZeroOneNSpec & \MfHiKOneZeroOnePSpec & \MfHiKOneZeroOnePsr/\MfHiKOneZeroOneNPsr & \MfHiKOneZeroOnePPsr \\
$3.0\eta$ & Matched $\Delta\theta$ ($K_r=81$) & \MfHiDthDth & \MfHiDthPix & \MfHiDthSpec/\MfHiDthNSpec & \MfHiDthPSpec & \MfHiDthPsr/\MfHiDthNPsr & \MfHiDthPPsr \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig1_iaaft_holography_benchmark.png}
\caption{Exact-power random-phase versus 2D IAAFT benchmark (Rev 4): (A) constructed H0 rejection rates and coherent H1 power with 95\% Clopper--Pearson CIs; (B) paired descriptive $z_{\mathrm{std}}$ shift across \RealNSpec{} bundled archival spectra (\RealNPsr{} pulsars); (C) matched-fit common-support geometric curvature check across $K\in\{61,81,101\}$ and matched angular step $\Delta\theta$; (D) copied external \ExtCohN{}-FITS archive context showing exploratory scaling spread ($\alpha\in[1.06,5.60]$, median \ExtAlphaMed, not recomputed offline).}
\label{fig:iaaft}
\end{figure}

In the synthetic H0 construction $I=\exp(1.25\,G)$ (combining exponentiation of fixed-modulus random-phase parabolic fields, right-skewed positive intensities, nonlinear phase coupling, and post-surrogate Hann windowing), exact-power \texttt{rfft2} random-phase testing rejects \SynNaiveFPR{}\% of trials (\SynNaiveFP/\SynNTrials, CI $[\SynNaiveCILo, \SynNaiveCIHi]$). Both 2D IAAFT estimators suppress rejections on this construction (\SynIAAFTOneFPR{}\% A1; \SynIAAFTTwoFPR{}\% A2; all-\SynNSurTot{} surrogate unwindowed residual median $\SynIAAFTHZeroRes$, max $\SynIAAFTHZeroMax$; post-windowed mismatch $\SynIAAFTHZeroWin$), while off-axis Algorithm 2 reaches \SynIAAFTTwoPwr{}\% detection power (\SynIAAFTTwoTP/\SynNTrials, CI $[\SynHOneATwoCILo, \SynHOneATwoCIHi]$; H1 residual median $\SynIAAFTHOneRes$) on synthetic coherent 12-arclet screens versus \SynIAAFTOnePwr{}\% for Algorithm 1.

On the \RealNSpec{} bundled archival Half-2 spectra (\RealNPsr{} unique pulsars), the matched-fit common-support comparison (Table~\ref{tab:matchedfit}) remains stable across all four resolution settings ($K\in\{61,81,101\}$ and matched $\Delta\theta$), favoring imported curvature over $0.25\eta$ on \MfLoKSixOneSpec--\MfLoKEightyOneSpec/\MfLoKEightyOneNSpec{} spectra and \MfLoDthPsr--\MfLoKEightyOnePsr/\MfLoKEightyOneNPsr{} unique pulsars, and over $3.0\eta$ on \MfHiKSixOneSpec--\MfHiDthSpec/\MfHiKEightyOneNSpec{} spectra and \MfHiKSixOnePsr--\MfHiKEightyOnePsr/\MfHiKEightyOneNPsr{} unique pulsars (reaching \MfHiDthSpec/\MfHiDthNSpec{} spectra, $p=\MfHiDthPSpec$, and \MfHiDthPsr/\MfHiDthNPsr{} pulsars, $p=\MfHiDthPPsr$, when angular steps are matched at $\Delta\theta_c/\Delta\theta_r=\MfHiDthDth$). Across these \RealNSpec{} spectra, 2D IAAFT (all-\RealNSurTot{} surrogate unwindowed residual median $\RealIAAFTRes$, max $\RealIAAFTMax$; post-windowed mismatch $\RealIAAFTWin$) yields systematically lower descriptive $z_{\mathrm{std}}$ than exact \texttt{rfft2} random-phase across both spectra ($p=\RealWilcoxSpecP$) and unique-pulsar averages ($p=\RealWilcoxPsrP$), with \RealNaiveNP/\RealNSpec{} unadjusted $p_{\mathrm{rank}}\le 0.05$ hits under exact random-phase (max $z_{\mathrm{std}}=+\RealNaiveZMax$) versus \RealIAAFTOneNP/\RealNSpec{} under 2D IAAFT Algorithm 1 (PSR B1540--06, $p_{\mathrm{rank}}=0.04$) and \RealIAAFTTwoNP/\RealIAAFTTwoNValid{} under off-axis Algorithm 2 (PSR B2045--16 at 340 MHz, $z_{\mathrm{std}}=+\RealIAAFTTwoZMax$, $p_{\mathrm{rank}}=0.04$). Because $M=\RealNSur$ surrogates yield minimum $p_{\mathrm{rank}}=0.02$, a 15-test Holm--Bonferroni adjustment has minimum adjusted $p=0.30$ and lacks power to reject any single spectrum at FWER $0.05$.

\section{Scope Boundaries and Reproducibility}
\textbf{Scope Boundaries.} Empirical conclusions are scoped strictly to: (i) the constructed $128\times 256$ synthetic H0 ($I=\exp(1.25\,G)$) and coherent 12-arclet H1 benchmarks ($N=\SynNTrials$), which do not isolate positivity from skewness/windowing or prove general calibration across arbitrary nulls (and exhibit approximate H0 IAAFT spectral residuals of $\SynIAAFTHZeroRes$ unwindowed / $\SynIAAFTHZeroWin$ windowed); and (ii) the \RealNSpec{} selected bundled archival Half-2 spectra (\RealNPsr{} pulsars) from \citet{stinebring2022,stinebring2022_data}, whose imported curvatures $\eta_{\mathrm{H1}}$ originate from an external \ExtCohN{}-FITS archive pre-pass (\texttt{copied\_external\_reference\_not\_recomputed}, copied from \texttt{data/stinebring2022\_cohort54\_summary.json} and strictly excluded from offline E2 recomputation claims). Matching $\Delta\theta$ assesses angular discretization sensitivity but does not match delay resolution ($\partial\tau/\partial\theta_i=\pm 2\eta\theta_i$) or effective Fourier-plane interpolation weights; curvature comparisons remain conditional descriptive evidence for the implemented pipeline. Lower descriptive $z_{\mathrm{std}}$ under 2D IAAFT does not prove physical coherence is absent in archival spectra or in high-resolution VLBI multi-arclet datasets such as PSR B0834+06 \citep{brisken2010}.

\textbf{Reproducibility and Licensing.} Lossless Half-2 arrays for all \RealNSpec{} spectra (\texttt{data/stinebring2022\_top15\_dynspec.npz}), \texttt{Table3\_Extended.csv}, symbolic \texttt{SymPy} checks, even/odd-grid \texttt{rfft2} unit checks, and \texttt{verify\_big3\_offline.py} are bundled for offline execution. Default verification checks SHA-256 hashes, POSIX LF, AST rules, privacy/PDF streams, BibTeX DOI/year parity, parity of all 130 generated macro definitions against E2 JSON, uniquely identified single-line Table~\ref{tab:iaaft} and Table~\ref{tab:matchedfit} rows (including exact inequality operators), and key abstract/prose summary phrases (figure graphics are not OCR-parsed), even/odd \texttt{rfft2} per-bin invariants, \texttt{SymPy} checks, matched-fit common-support geometry replay across all four resolution modes, and real IAAFT execution on bundled \texttt{B2217+47}. Full replay (\texttt{--full-replay}) recomputes every field inside \texttt{recomputed\_offline\_e2} with strict integer type equality and continuous tolerance ($\mathrm{atol}=10^{-9}$, $\mathrm{rtol}=10^{-6}$), while separately verifying \texttt{copied\_external\_reference\_not\_recomputed} via exact source-file SHA-256 and parsed JSON payload equality. Author code is MIT, manuscript CC-BY-4.0, third-party pulsar spectra excluded under Zenodo \texttt{6413233} CC-BY-4.0 (\texttt{THIRD\_PARTY\_LICENSES.md}).

\textbf{AI Assistance Disclosure.} Computational implementation, symbolic verification scripting, and packaging automation were assisted by AI tools under the direction and scientific responsibility of the author.

\bibliographystyle{plainnat}
\bibliography{references}
\end{document}